\documentclass[final,3p]{elsarticle}
\usepackage{times}
\usepackage{amsmath,amssymb,booktabs,array}
\usepackage[hidelinks,unicode]{hyperref}
\hypersetup{pdfauthor={Yin Haining},pdftitle={How Many Weights Witness Worst-Case Performance? Finite-Capacity Gaps in Unbounded Knapsack},pdfsubject={Test instances for knapsack heuristics and harmonic bin packing}}
\makeatletter
\let\ps@pprintTitle\ps@plain
\newenvironment{papertable}{\begin{center}\begin{minipage}{\linewidth}\def\@captype{table}\centering}{\end{minipage}\end{center}}
\makeatother
\newcommand{\QED}{\unskip\nobreak\hfill\penalty50\hskip1em\hbox{}\nobreak\hfill$\square$}
\newcommand{\Thm}[1]{\par\medskip\noindent\textbf{#1.}\ }
\newcommand{\parthead}[1]{\par\smallskip\noindent\textit{#1.}\ }

\begin{document}
\begin{frontmatter}

\title{How Many Weights Witness Worst-Case Performance?\\Finite-Capacity Gaps in Unbounded Knapsack}
\author{Yin Haining\corref{cor}}
\ead{yin.haining@outlook.com}
\cortext[cor]{Corresponding author. \href{https://orcid.org/0009-0002-0767-5417}{ORCID iD 0009-0002-0767-5417}.}
\affiliation{organization={Independent Researcher},city={Shanghai},country={China}}

\begin{abstract}
How many distinct weights must a test allow to recover a knapsack rule's worst performance at each capacity? For total-value greedy, we study the gap between the worst ratios of optimal to greedy profit with and without a limit of $j$ weights. For $j\le4$ the supremum is approached only as capacity tends to infinity. With minimum allowed weight one, every $j\ge5$ has a finite maximum. For any fixed minimum weight, the ratio of the maximum gap to any fixed positive power of the limiting gap tends to infinity as $j$ grows. As the error tolerance vanishes, testing all capacities requires at least twice as many weights to leading order as testing only sufficiently large capacities. The gaps transfer to harmonic bin packing on integer grids excluding the smallest class. Two further rules share a sharp $2/3$ profit guarantee. With a shortlist of $b$ types, the maximum gap is constant from two through $b+1$ test weights and vanishes at $b+2$ for $1\le b\le A/2$, $A\ge4$. Adaptive choice needs asymptotically $\log_2 A$ weights for equality as the minimum weight $A$ grows, but eventually just three at each fixed error in $(0,1/28)$.
\end{abstract}

\end{frontmatter}

\section{How much can a small example tell us?}\label{sec:start}

Two shortcuts can hide a bad example. One can limit the number of distinct sizes or test only very large capacities. For total-value greedy the two shortcuts interact. The first failure of the large-capacity prediction occurs at five weights when the minimum weight is one. Theorem~4a shows that a test calibrated at large capacities can miss a gap larger than every fixed positive power of its calibration error. Take bins of capacity 41 and integer sizes from 6 to 41. The asymptotic competitive ratio of Harmonic$_7$ rises from $3/2$ for at most two sizes to $5/3$ for at most three. Sections~\ref{sec:classical} and~\ref{sec:restart} derive both ratios from a single knapsack calculation.

Even unused items can matter. At capacity 12 take (weight, profit) pairs
\[
 (4,4),\quad (5,5),\quad (6,6),\quad (8,12).
\]
Try each type at maximum multiplicity and add the best fitting item from a shortlist if possible. Keep the best trial. Shortlist the two densest types fitting twice, ties to heavier items. Neither 6 nor 5 fits after 8. The rule earns 12, while $8+4$ earns 16. Delete 5 or 6 and the rule finds that optimum. In fact it solves \emph{every} instance with at most three weights in $[4,12]$.

\parthead{Rules and witnesses}
A menu $M$ assigns nonnegative real profits to distinct integer weights $w\in[A,C]$, where $1\le A\le C$ are integers. Copies are unlimited. Write $Z(M)$ for the maximum profit at total weight $\le C$. For $L_b$ rank types fitting twice by decreasing profit per unit weight (density), ties to heavier items. Keep the first $b$ or all if fewer. For each $w\in M$ try $\lfloor C/w\rfloor$ copies and a most profitable fitting extra from this list. Keep the best trial. The adaptive rule $H$ chooses the extra from all of $M$. An empty choice adds zero. Every remainder is below $C/2$, so every possible extra fits twice. Hence $L_1\le L_b\le H\le Z$, with $L_b$ nondecreasing in $b$.

For a rule $P$ at a fixed pair $(C,A)$ define
\[
 \Gamma^P_j=\sup_{|M|\le j}\frac{Z(M)}{P(M)},\qquad
 \Gamma^P=\sup_M\frac{Z(M)}{P(M)},\qquad \Delta_j^P=\Gamma^P-\Gamma^P_j ,
\]
over menus with $Z>0$. All weights and profits may change at fixed $C,A$. Write
\[
 s_\varepsilon^P(C,A)=\min\{j\ge1:\Delta_j^P\le\varepsilon\},\qquad
 s_\varepsilon^P(A)=\sup_{C\ge A}s_\varepsilon^P(C,A).
\]
Error is additive in $Z/P$. Zero means equal suprema. Even unpacked types count. Each capacity has its own target. For the uniform $2/3$ guarantee for $L_b$ and $H$ alone, two types suffice in the limit. At $C=2nA$, $n\ge2$, the pairs $(A,1)$ and $((n+1)A,2n-1)$ give $Z=3n-2$ and $L_b=H=2n$.

\Thm{Theorem 1 (witness size)}
Let $A\ge4$, $1\le b\le\lfloor A/2\rfloor$, $K_0=\lfloor3A/2\rfloor$, $\theta_b=(K_0-b)/(2K_0)$ and $a=\log_2 A$. Both rules have sharp uniform profit guarantee $2/3$ for each such $A,b$. Table~\ref{tab:witness} gives their witness sizes over capacities.
\begin{papertable}
\caption{Witness sizes at each accuracy. For $H$ in the middle row, fix $\varepsilon$ and take $A$ sufficiently large.}\label{tab:witness}
\begin{tabular}{@{}lcc@{}}
\toprule
Accuracy & Shortlist $L_b$ & Adaptive $H$\\
\midrule
Exact & $b+2$ & $a+O(\log a)$ as $A\to\infty$\\
$0<\varepsilon<1/2$ & $b+2$ if $\varepsilon<\theta_b$, else $2$ &
 $3$ if $\varepsilon<1/28$, else $2$\\
$\varepsilon\ge1/2$ & $1$ & $1$\\
\bottomrule
\end{tabular}
\end{papertable}
At $A=40\,000$ and error $0.01$, the sizes for $L_1,L_{20\,000},H$ are $3,20\,002,3$. All three maxima occur at the same capacity $C=360\,000$ (see Table~\ref{tab:common}). For $H$ the limits do not commute.
\[
 \lim_{\varepsilon\downarrow0}\lim_{A\to\infty}s_\varepsilon^H(A)=3,\qquad
 \lim_{A\to\infty}\lim_{\varepsilon\downarrow0}s_\varepsilon^H(A)=+\infty.
\]

\parthead{A transfer principle}
For integers $j\ge1$, $b\ge0$, let $Z_j$ be the best profit using at most $j$ types. Assume $\Gamma^P<\infty$ and that each $M$ with $Z(M)>0$ has $P(M)>0$ and a set $D\subseteq M$ of at most $b$ types such that $P(T)\le P(M)$ whenever $D\subseteq T\subseteq M$ and $Z(T)>0$. Submenus inherit profits from $M$. Then
\[
 \Gamma_j^P\le\sup_M Z_j(M)/P(M)\le\Gamma_{j+b}^P,\qquad
 \Delta_{j+b}^P\le2^{-j}\Gamma^P .
\]
For the first inequality use menus of size at most $j$. For the second keep $D$ and the types attaining $Z_j$. The last bound follows from $Z_j\ge(1-2^{-j})Z$~\cite[Corollary 3]{Chirkov2006}. For $H$, $D=\varnothing$ gives eight types at error $0.01$. Section~\ref{sec:approx} gives three for large $A$, compared to four for total-value greedy (Theorem~4).

For any ranking preserved under deletions keep the shortlist. Then $b+\lceil\log_2(2/\varepsilon)\rceil$ types suffice for $0<\varepsilon<1$, since repeating a densest type earns over half of $Z$. All $b$ extra types can be needed at $j=2$ even under redesign (Proposition~2), beyond support bounds for one instance~\cite{Berndt2023}.

\parthead{Relation to earlier work}
Theorems 8 and 12 of our preprint~\cite{Preprint} give the adaptive separation. The examples at capacities 720 and 1181 in Appendix~\ref{app:adaptive} also come from that work. We replace its sieve bound $a-\log_2 a-O(1)$ by the elementary selection bound $a-3\log_2 a-O(1)$. The preprint treats one backup. Here we allow $b$ backups and prove necessity even under redesign. For total-value greedy we compare the finite and limiting gaps at each type cap. The transition at five types concerns this comparison for total-value greedy, a different rule from the adaptive one in the earlier examples.

The composite rule~\cite[Theorem 2]{Kohli1995} already guarantees $2/3$. It and total-value greedy score six on $(2,3),(3,4)$ at $C=5$, where $H=7$, and fifteen on $(1,1),(5,11)$ at $C=9$, where $H=12$. For background on unbounded knapsack and earlier greedy rules, see~\cite[Section 8.5]{Kellerer2004} and Iyer~\cite[pp.~15--17]{Iyer1997}.

\section{The cost of preselecting the extra item}\label{sec:fixed}

Let $K=\lfloor C/2\rfloor$. Call a weight above $K$ heavy and all others light. For $C\le3A$ a three-item packing is possible only at equality with all weights $A$. In a pair of light items the more profitable one fits twice. A heavy item paired with a light one is tested by $H$. Thus $H=Z$ in this range. There are at most $\lfloor A/2\rfloor+1$ eligible weights, so a list of at least that size gives $L_b=H$ throughout this range. This explains the cutoff in Theorem~1. Here $L_b$ is also exact on menus of at most $b+1$ types, since a heavy item leaves at most $b$ light types to shortlist.

\parthead{A bound for all $A,b\ge1$}
Normalize $L_1=1$. If a light type exists, let $y$ be the top weight and $\lambda$ its density. Repetition gives $\lambda C<3/2$, settling light-only packings. With a heavy item leaving $r<y$, the gain above one is at most $\lambda r<1/2$. For $r\ge y$ the heavy trial includes $y$, so the gain is at most $\lambda(r-y)\le(K-y)/(C-y+1)<1/2$. Without light types one item suffices. Thus $Z<3L_1/2$ for positive instances, and $L_b\ge L_1$.

\Thm{Proposition 2 (every capacity)}
Under the assumptions of Theorem~1,
\[
 \Gamma^{L_b}(C,A)=
 \begin{cases}
  1 & K<A+b,\\
  4/3 & K\ge A+b,\ C=6b+3,\\
  1+(K-b)/(2K) & \text{otherwise}.
 \end{cases}
\]
If $K\ge A+b$, then $s_0^{L_b}(C,A)=b+2$. An extremal menu admits an optimum using only two types (Appendix~\ref{app:lists}).

\parthead{Construction}
If $K<A+b$, every light type is shortlisted and $C<3A$. Otherwise set $x=K-b$ and $D=\max\{2K,x\lfloor C/x\rfloor\}$. Use
\[
  (w,w)\quad(x\le w\le K), \qquad (C-x,D).
\]
The shortlist consists of $x+1,\ldots,K$. None fits in any trial. For a light $w>x$ the remainder is at most $C-2(x+1)\le2b-1$, and the other remainders are at most $x$. Every light $w>x$ fits exactly twice. Hence $L_b=D$. The heavy item and $x$ earn $D+x$. Since $K\ge3b$, $4x>C$. Three copies fit only for $K=3b$, where $3x=2K$, or $C=6b+3$, where $3x=C>2K$. Only the latter raises $D$ above $2K$. The same supremum holds without ties. Give each light $w$ profit $w+\eta(w-x)$ and let $\eta\downarrow0$. The densities increase strictly and the shortlist stays fixed.

\parthead{Upper bound with a heavy item}
Normalize $L_b=1$. Every weight $w$ has profit at most $1/\lfloor C/w\rfloor$ by repetition. Consider a packing with a heavy item leaving $r\le K$ and at least one light item. Let $p$ be the largest density among its light items. If some shortlisted weight $f\le r$ has density at least $p$, the heavy trial earns at least the heavy profit plus $pf$. The excess over one is at most
\[
 p(r-f)\le\frac{K-f}{C-f+1}\le\frac{K-2b}{C-2b+1}<\frac{K-b}{2K}.
\]
Here $p\le 1/(f\lfloor C/f\rfloor)\le1/(C-f+1)$. At $C=6b+3$ the penultimate bound is $1/4$.

If no such $f$ exists, a densest used light type is omitted, so all $b$ shortlisted weights exceed $r$ and have density at least $p$. The largest weighs at least $r+b$ and fits twice. The excess is at most $pr\le r/(2(r+b))\le(K-b)/(2K)$. At $C=6b+3$ we also have $r\le K-b=C/3<2A$, so at most one light item fits and earns at most $1/3$.

\parthead{Light items alone}
We show strict inequality. Put $D=\lfloor C/3\rfloor$. With no item of weight at most $D$, at most two fit, each earning at most $1/2$. Otherwise let $y\le D$ maximize density $\lambda$ among these smaller items, breaking ties toward the heavier. Let $\ell\le2$ count packed weights $w>D$.

If $y$ is shortlisted, repetition gives $\lambda C<4/3$, $\lambda y\le1/3$ and $\lambda\le1/(C-y+1)$. For each packed $w>D$ of profit $v_w$, write $r=C-2w<C/3$. If $r<y$ then $2v_w+\lambda r\le1+\lambda(y-1)<4/3$. Otherwise the trial adds at least $\lambda y$, so $2v_w+\lambda r\le1+\lambda(r-y)<4/3$. Thus the entire packing earns at most
\[
 \left(1-\frac{\ell}{2}\right)\lambda C+\frac12\sum_{w>D}\bigl(2v_w+\lambda(C-2w)\bigr)<4/3 ,
\]
summing over the $\ell$ packed copies.

If $y$ is omitted, all $b$ shortlisted weights exceed $D$. The largest weighs at least $D+b$, so $\lambda\le1/(2(D+b))$. Total profit is at most
\[
 \frac{\ell}{2}+\frac{C-\ell(D+1)}{2(D+b)}
 \le 1+\frac{C-2D-2}{2(D+b)} .
\]
As $D\ge2b$, $K\ge D+b$. For $C=3D$ or $3D+1$ the last numerator is below $D$. For $C=3D+2$ it is $D$ but $K>D+b$. Both give strictly less than $1+(K-b)/(2K)$. At $C=6b+3$ use $(2b-1)/(6b+2)<1/3$.

\parthead{Why all $b+2$ types are necessary}
With a heavy item in a menu of size at most $b+1$, all light types are shortlisted, so the first heavy-item bound applies whenever a companion is present. A lone item earns at most one. These strict gaps are uniform over profits at fixed $C$, since the estimates depend only on finitely many integer weight patterns. This proves necessity even for the supremum.\QED

\Thm{Proposition 3 (the missing weights)}
Under Theorem~1's assumptions the full error curve is
\[
 \sup_{C\ge A}\Delta_j^{L_b}(C,A)=
 \begin{cases}
  1/2 & j=1,\\
  \theta_b & 2\le j\le b+1,\\
  0 & j\ge b+2.
 \end{cases}
\]
At $j=1$ the supremum is never attained. Throughout the middle range $C=2K_0$ attains it.

\parthead{Proof}
Fix $2\le j\le b+1$. Up to $3A$, the $j$-type ratio is one. Proposition~2 gives the maximum at $2K_0$, with $\theta_b\ge1/3$. Above $3A$ we show $\Gamma^H_2\ge7/6$. Since $L_b\le H$, this gives $\Delta_j^{L_b}<3/2-7/6=1/3$.

For $3A<C<4A$ use $d=A$, and for $C=4A$ use $d=A+1$. Put $x=C-2d$. Since $d<x<2d$, the types $(d,2),(x,3)$ have $H=6$ and earn seven by packing $x+d+d$. For $C>4A$ set $R=\lfloor(C-1)/2\rfloor$, $n=\lfloor R/A\rfloor$, $q=\lfloor C/A\rfloor$. The types $(A,1/q)$ and $(C-R,1-1/q)$ have $H=1$. One heavy and $n$ light items earn $1+(n-1)/q\ge7/6$ since $n\ge2$ and $q\le2(n+1)$. The limit $3/2$ for fixed $A$ gives sharpness by Proposition~2. The strict uniform bound and $\Gamma_1=1$ give the first case. Proposition~2 gives the last.\QED

\section{Can large capacities certify the testing gap?}\label{sec:classical}

Write $q(w)=\lfloor C/w\rfloor$. Total-value greedy~\cite[Section 2]{Kohli1992} takes $q(w)$ copies maximizing $q(w)v_w$, where $v_w$ is unit profit, and repeats on the remainder. Let $T$ be any rule that keeps this first batch and may add items. Deleting $(3,4)$ from $(3,4),(4,5),(6,11)$ at $C=10$ raises recursive greedy from 12 to 16. Yet the transfer conclusion with $b=0$ still holds.

Normalize the best first batch to one. Prices are capped by $p(w)=1/q(w)$. Keep just the types of a packing using at most $j$ types, set prices to their caps and multiply the lightest price by $1+\eta$. This forces that type first, leaving no item that fits~\cite[Table 1]{Kohli1992}. Let $\eta\downarrow0$. Thus $\Gamma_j^T=\sup_M Z_j(M)/T(M)$ equals the largest capped profit using at most $j$ weights, for every tie rule.

Put $d_1=1$, $d_{i+1}=d_i(d_i+1)$, $S_j=\sum_{i=1}^j1/d_i$ and $E_j=S_\infty-S_j$. The reciprocal of the single-type guarantee in~\cite[Theorem 3]{Chirkov2006} is $S_j$ (see also~\cite{Chirkov2020}). Appendix~\ref{app:grid} adapts~\cite[Appendix A]{Kuhlmann2026} to characterize equality on the integer grid.
\[
 \Gamma_j^T=S_j\quad\Longleftrightarrow\quad
 \sum_{i=1}^j\max\{A,\lfloor C/(d_i+1)\rfloor+1\}\le C .
\]
Thus $\Delta_j^T\to E_j$ at fixed $A,j$ as $C\to\infty$. But
\[
 \Delta_j^T-E_j=(S_j-\Gamma_j^T)-(S_\infty-\Gamma^T).
\]
Both deficits are nonnegative. Which is larger at the \emph{same} capacity?

\Thm{Theorem 4 (finite capacities versus the limit)}
Write $U_j(A)=\sup_{C\ge A}\Delta_j^T(C,A)$. For $1\le j\le4$ and every $A$, $U_j(A)=E_j$ and no finite capacity attains it. For $j\ge5$, $U_j(1)>E_j$ and a capacity $C\le(j-1)d_{j+1}$ attains $U_j(1)$. Moreover $U_j(1)/E_j\to\infty$ as $j\to\infty$.

In particular $s_{0.01}^T(A)=4$ for all $A$, since $E_4\le2/1806<0.01<1/42<E_3$. Both $E_j$ and $U_j(A)$ vanish as $j$ grows, since $U_j(A)\le2^{-j}S_\infty$ by transfer. At $A=1$ and error $5\cdot10^{-7}$, five types suffice for all large $C$, but $C=1427$ needs six. Replacing 5 in $(714,476,204,28,5)$ by 4 and 1 increases the capped optimum by $143/144783420>3E_5$ (Appendix~\ref{app:five}).

\parthead{Proof}
We first bound the number of types in a smallest optimal support. This forces the first quotients when a gap is possible. For up to four types we bound the cost of compressing the remaining items. For five or more, Appendix~\ref{app:five} constructs a short remainder where three types improve on every pair.

In a capped optimum of minimum support $m$, the $m$ weights have distinct subset sums. Otherwise exchange disjoint equal-weight subsets for more profit or, on a tie, until a type disappears. Thus $C\ge2^m-1$. For the upper bounds we need only $2\le j<m$, since $\Gamma_1^T=1$ and $\Gamma^T<S_\infty$. For $m\ge3$, $C\ge7$ and $A\le C/3$, so $W_i=\lfloor C/(d_i+1)\rfloor+1$ for $i=1,2$ fit together. Thus $\Gamma^T>S_2=\Gamma_2^T$ by minimality, forcing quotient one by Appendix~\ref{app:grid}. Reduce its weight to $W_1$.

For $m\ge4$, $C\ge15$. Put $X=C-W_1$, $R=X-W_2$. At least three distinct types remain, so $X\ge A+(A+1)+(A+2)$. Thus $R-A\ge2X/3-\lfloor C/3\rfloor\ge-2/3$. Integrality gives $R\ge A$, so $\Gamma_3^T\ge3/2+R/C$. Order items by nondecreasing $q$. If the second quotient is at least four, $\Gamma^T\le1+5X/(4C)$. If it is three, no further three fits, giving $\Gamma^T\le1+1/3+5(X-\lfloor C/4\rfloor-1)/(4C)$. Subtracting gives $\Delta_3^T\le -1/24+7/(8C)$ or $-1/48+9/(16C)$, respectively. Both bounds are at most $1/60$ and negative for $C\ge31$.

Otherwise the second quotient is two. Reduce its weight to $W_2$. A third quotient six gives $\Gamma_3^T=S_3$. Larger quotients give $\Delta_3^T\le R/(7C)<1/42$. For $m\ge5$, $C\ge31$ forces this pair and at least three further types fit in $R$. Appendix~\ref{app:grid} bounds the loss from compressing the rest to two types by $E_4$. For $j\ge5$ Appendix~\ref{app:five} forces $j-2$ quotients and leaves at most 38 units on which three types beat every pair.

At $A=1$ Appendix~\ref{app:grid} gives $\Gamma_j^T=S_j$ above $(j-1)d_{j+1}$, hence $\Delta_j^T<E_j$ there. Any larger supremum is attained below or at this cutoff.\QED

\Thm{Theorem 4a (cost of testing all capacities)}
Fix $A$. For some $K_A>0$ and all large $j$,
\[
 U_j(A)\ge \exp(-K_A 2^{j/2}).
\]
Thus $U_j(A)/E_j^\lambda\to\infty$ for every fixed $\lambda>0$. If $\ell_\varepsilon$ is the number of weights needed at all sufficiently large capacities, testing every capacity requires
$s_\varepsilon^T(A)\ge2\ell_\varepsilon-O_A(1)$ as $\varepsilon\downarrow0$.

\parthead{Proof}
Take $k\ge3$, $h\ge1$. Put $t=d_k$ and $D=d_{k+1}=t(t+1)$. We will prescribe the first $k$ quotients $d_1,\ldots,d_k$ and force $h+1$ further parts where $j=k+h$. In the capped problem merge $m$ copies of $w$ into one admissible item of weight $mw$. This gives $p(mw)\ge m p(w)$ since $m\lfloor C/(mw)\rfloor\le\lfloor C/w\rfloor$. Conversely, $j$ items use at most $j$ types.

\parthead{Selecting the tail}
Take $u_0$ the least power of two at least $A$. For $1\le i\le h$, write $M_i=\sum_{a<i}u_a$ and let $u_i$ be the least power of two at least $128 i^2 M_i^2$. Put $U=u_h$, $N=U+M_h$ and $P=N+UN+1$. We join these parts to the quotient prefix at one capacity $C$ with $U\mid C+1$. Assume $t>10^4P^4$.

\parthead{Choosing the capacity}
The numbers $m_i=d_i+1$ for $i<k$ are pairwise coprime with product $t$, and $t/m_i\equiv-1\bmod m_i$. Let $Q$ be the product of those $m_i$ with $i<k-1$ having no prime divisor at most $N$. Choose $z$ uniformly among multiples of $2Q$ in $[t/(8P),t/(5P)]$. As $m_1=2$ is excluded from $Q$, we have $2Q\mid t/m_{k-1}$. The interval thus contains at least $N$ choices since $m_{k-1}>\sqrt t>100P^2$. Put $e_i=(-z)\bmod m_i$ and
\[
 V=(N+1)t+\sum_{i<k}e_i\,t/m_i,\qquad W=V+b-1,\qquad C=(t+1)W-b.
\]
Now $V\equiv z\bmod t$ and $C+1=(t+1)V+t(b-1)$. Since $t$ has exactly one factor 2 and $z$ is even, $U\mid C+1$ fixes one class of $b$ modulo $U/2$. Sample $b$ uniformly in it from $[1,UN]$. At most $N$ digits $e_i$ are nonzero (one per prime at most $N$, plus the last digit). Thus
\[
 (N+1)D-1\le C<(2N+2)D,\qquad 1/(8P)\le\{W/t\}\le1/(4P).
\]
The minimal weights $(C+1+e_i)/m_i$ leave $W+N$, by summing and using $\sum_{i<k}1/m_i=1-1/t$. Here braces denote fractional part, $q(W)=t$ and $C\bmod W=W-b$.

For every $x\le N$ and residue $a$ we have $\Pr(C\equiv a\bmod x)\le4\gcd(x,U)/x$. Put $g=\gcd(x,t)$, $e=\gcd(g,2)$. A progression of length $L\ge m$ and step $s$ hits a given residue modulo $m$ at most $\lceil L\gcd(s,m)/m\rceil$ times. First we need $z\equiv a+1\bmod g$, of probability at most $2e/g$ since $\gcd(2Q,g)=e$. Given such $z$, the $2N$ capacities have step $tU/2$. As $t/2$ is odd and $U$ a power of two, $\gcd(x,tU/2)=(g/e)\gcd(x,U)$. Multiplying the conditional bound $2g\gcd(x,U)/(ex)$ by $2e/g$ proves the claim.

\ifdefined\TfourNotesPage\TfourNotesPage\fi

\parthead{Forcing the last prefix weight}
Write $r_x=C\bmod x$. For $x\le W+N$, $x\ne W$, we claim $r_x\le W-P$. Otherwise $x=W+a$ with $0<|a|\le P$ and, for $n=q(x)-t$,
\[
 0<x-r_x=b+(t+1)a+nx<2P.
\]
Since $x\ge3t-P$, $|n|\le2P$ and $|nW/t+a|\le4P^2/t<1/(8P)$. For $0<|n|\le2P$, the distance of $nW/t$ to the nearest integer is $|n|\{W/t\}\in[1/(8P),1/2]$, a contradiction. Thus $n=0$ and $a=0$.

Thus a packing into $W+N$ without $W$ loses at least $1/C^2$ against $p(W)+N/C$. Indeed, after multiplying the profit by $C$ and subtracting $W+N$, the former gives at most $(W+N)(W-P)/(C-W+P)$ and the latter gives $W(W-b)/(C-W+b)$. The latter denominator is smaller and the numerator difference is $W(P-N-b)+NP\ge W$.

\parthead{Forcing every tail part}
For a partition of $N$, the integer score $\sum x r_x$ orders profits whenever scores differ, since
\[
 C^2\Big(\sum p(x)-N/C\Big)=\sum x r_x+\sum\frac{x r_x^2}{C-r_x},
 \qquad 0\le\sum\frac{x r_x^2}{C-r_x}\le\frac{N^3}{C-N}<\frac12.
\]
The single $u_0$ uniquely maximizes score at $u_0$ since $x r_x\le x(x-1)$ and every $u_i$ divides $C+1$. At step $i$ write $u=u_i$, $M=M_i$. A partition of $u+M$ omitting $u$ and having all $r_x\le u-M-1$ scores at most $(u+M)(u-M-1)<u(u-1)$. Any obstruction must have $0<|x-u|\le M$ and $1\le x-r_x\le2M$. Since $g=\gcd(x,U)$ is a power of two below $2u$, it divides $u$, hence $x-u$, so $g\le M$. As $x-r_x\equiv1\bmod g$, there are at most $1+2M/g$ possible residues for $C$ for this $x$. Their total probability is at most $12M/(u-M)$. Summing over at most $2M$ neighbors and then all levels gives
\[
 \sum_{i=1}^h \frac{24 M_i^2}{u_i-M_i}<\sum_{i\ge1}\frac{3}{8i^2}<1 .
\]
One capacity avoids every obstruction. Each step forces $u_i$ and leaves $M_i$, so the $h+1$ parts are the unique highest-scoring partition.

\parthead{Conclusion}
Let $V_*\ge S_k+N/C$ be the constructed profit. Choose a restricted optimum with at most $k+h$ items. Below $S_k$ it loses more than $N/C$ against $V_*$. Otherwise it must begin with the first $k-1$ quotients. Indeed, after the first $i-1$ correct quotients the cost $\sum 1/(q+1)$ left is less than $1/d_i$. A first deviation must have $q>d_i$, leaving profit strictly below $(1+1/(d_i+1))/d_i=1/d_i+1/d_{i+1}$, as in Appendix~\ref{app:grid}. Reduce these $k-1$ items to minimum weights at unchanged profit. At most $h+1$ items remain. Omitting $W$ now loses at least $1/C^2$. Taking it leaves $N$ for at most $h$ items under the test restriction. Fill slack by enlarging a part, or use $N$ for an empty tail. Since a score difference of one costs more than $1/(2C^2)$, $\Gamma_{k+h}^T<V_*-1/(2C^2)$ while $\Gamma^T\ge V_*$. Hence $\Delta^T_{k+h}>1/(2C^2)$. 

Finally $\log N=O_A(2^h)$ by iterating $M_{i+1}\le257 i^2M_i^2$ with $M_{h+1}=N$. Since $\log t=\Theta(2^k)$, take $k=\lceil j/2\rceil+b_A$, $h=j-k$ for a large enough constant $b_A$. Then $t>10^4P^4$ and $\log C=O_A(2^{j/2})$. For fixed $\lambda>0$, $U_j(A)/E_j^\lambda\to\infty$ follows from $\log(1/E_j)=\Theta(2^j)$. Since $s=s_\varepsilon^T(A)\ge\ell_\varepsilon\to\infty$, $U_s(A)\le\varepsilon$ gives $s\ge2\log_2\ln(1/\varepsilon)-2\log_2 K_A$. Apply $\ell_\varepsilon=\log_2\ln(1/\varepsilon)+O(1)$ from Appendix~\ref{app:grid}.\QED

\ifdefined\TfourNotesTable\TfourNotesTable\fi

\section{Which light weights can matter?}\label{sec:residual}

For the remaining sections we omit the superscript for $H$ and write $s=s_0$. For $A\ge4$ and $3A<C\le4A$, the $7/6$ bound of Proposition~3 is tight. One or two items earn at most $H$ and four require all weights $A$. For three items of weights $x\ge y\ge z$ write their profits $u,v,w$ and normalize $H=1$. Since $x\le C-2A\le C/2$, $3z\le C$ and $2y+z\le C$, we have $u\le1/2$, $w\le1/3$ and $2v+w\le1$ if $v\ge w$ (take three copies of $y$ if possible, else two plus $z$). If $v<w$ use $2v+w\le3w$. Thus $u+v+w\le7/6$.

Write $H_C$ when stressing the trial capacity. Removing a heavy item and one companion will reduce the search to weights below $4A$ for $C>4A$, $A\ge4$. Write $R=\lfloor(C-1)/2\rfloor$.

\Thm{Lemma 5 (prices at a prescribed capacity)}
For any $C$, fix allowed integer weights $D\subseteq[1,C]$ and an integer budget $0\le B\le C$. To maximize packing profit at $B$ under $H_C\le1$, enumerate sets $T=\{d_1<\dots<d_m\}\subseteq D$ with $\sum_i d_i\le B$ and distinct subset sums. Include the empty set. Put $d_0=v_0=0$ and compute in increasing order
\[
 q_i=\lfloor C/d_i\rfloor,\quad r_i=C\bmod d_i,\quad
 j_i=\max\{j:d_j\le r_i\},\quad v_i=(1-v_{j_i})/q_i .
\]
Take the best unrestricted packing at $B$ for each resulting price vector. A bound on the number of weights can be imposed directly on $|T|$.

\parthead{Proof}
Since $r_i<d_i$, the recursion is triangular. Inductively $1/(q_i+1)\le v_i\le1/q_i$, since any positive predecessor fits at least $q_i+1$ times. Prices are nondecreasing. A quotient drop gives this by the bounds, and for equal quotients the remainder decreases, so the predecessor price cannot increase. Thus every main-item test earns exactly one on a nonempty candidate.

For any feasible target minimize the number of types earning at least that much. Deletion or lighter substitution forces prices $p_i$ to increase strictly from $p_0=0$. The equal-weight exchange of Theorem~4 gives distinct subset sums and $2^m\le B+1$ (see also~\cite[proof of Theorem 1]{Aliev2018}).

It remains to show why the recursion suffices. For nonempty $T$ put
\[
 t=\min_{i:\,v_i>v_{i-1}}\frac{p_i-p_{i-1}}{v_i-v_{i-1}},\qquad x_i=p_i-tv_i .
\]
Then $t>0$ and $0=x_0\le x_1\le\cdots\le x_m$, with at least one equality. Since every row for $v$ is tight, $q_i x_i+x_{j_i}\le1-t$. Thus $t\le1$, and $t=1$ forces $p=v$. If $t<1$ and the packing earns no more at $v$ than at $p$, the feasible prices $x/(1-t)$ earn at least as much as $p$. Their equality permits a deletion or a lighter replacement, again a contradiction. The recursion therefore reaches the target. The finite enumeration proves attainment.\QED

\Thm{Lemma 6 (residual problem)}
For $A\ge4$ and $C>4A$, $Y=\Gamma-1$ is the largest profit under $H_C\le1$ of a nonempty packing with total weight $W$, largest used weight $d$ and
\[
 A\le d\le 4A-4,\qquad W+d\le R .
\]
Every used weight is at least $A$. For $\Gamma_j-1$, $j\ge2$, limit the packing to $j-1$ distinct weights. Lemma~5 gives its prices at $C$. In particular, one residual type $w$ yields
\begin{equation}\label{eq:single}
 \Gamma_2-1=\max_{A\le w\le R/2}
 \frac{\lfloor R/w\rfloor-1}{\lfloor C/w\rfloor}.
\end{equation}

\parthead{Proof. Why a heavy item suffices}
Normalize $H_C=1$. For any $A\le d<C/4$ the two-type construction of Proposition~3 with $d$ in place of $A$ earns $1+(n-1)/q$, where $n=\lfloor R/d\rfloor\ge2$, $q=\lfloor C/d\rfloor$. We show that each packing with no heavy item is matched by such a construction.

Call weights above $C/3$ large, those in $[C/4,C/3]$ medium and the rest small. Write $n_L,n_M$ for the large and medium counts. If a small item occurs, let $d$ be the weight of a densest one in this packing, of price $z$ and density $p=z/d$. Thus $qz\le1$ and $C\le2(n+1)d$. With no small item use $d=\lfloor(C-1)/4\rfloor$ and $p=z=0$.

If $n_L/2+n_M/3\le1$, assign each nonsmall item $(x,v)$ the number $j=2$ or $3$ according to its class. Then $r=C-jx<C/3\le nd$. Both $pC$ and $jv+pr$ are bounded by $1+(n-1)/q$. Indeed $pC\le1+1/q$. For $r<d$ use $jv\le1$ and $pr\le1/q$. For $r\ge d$ use $jv+z\le1$ and $p(r-d)\le(n-1)/q$. At $x=C/4$, four copies fit and $3v+z\le3/4+1/4$ still holds. The sum of the nonsmall profits plus $p$ times the unused weight after taking them is
\[
 (1-n_L/2-n_M/3)pC+\sum_{\text{nonsmall }(x,v)}(jv+pr)/j,
\]
a convex combination of these bounds.

If $n_L/2+n_M/3>1$, four medium items can only be four copies of $C/4$ and earn at most one. The remaining cases are $(2,1)$ and $(1,2)$. The nonsmall profit is at most $7/6$. For $(1,2)$ use $1/2+2/3$. For $(2,1)$, two copies of the lighter large item leave room for the medium item, so the bound is $1/2+1/2+(1/3)/2$.

With no small item the last bound suffices, since $d=\lfloor(C-1)/4\rfloor\ge4$ gives $q\le6$. Otherwise the residual capacity $t$ satisfies $d\le t<C/6$. For $t<C/8$ we have $n\ge4$ and $q/6+t/d<7(n+1)/12\le n-1$, so $7/6+pt\le1+(n-1)/q$. If $t\ge C/8$, two large items and a medium item would leave less than $C/12$, so only $(1,2)$ is possible. Its large item $x$ and medium items $y\ge z'$ satisfy $2x+z'\le C$, since $2t+2y+z'\ge C$. The three profits sum to at most $1/2+1/3+(1/3)/2=1$. Finally $n\ge3$ and $t/d<(n+1)/3\le n-1$.

\parthead{Remove and restore two items}
Delete the heavy item and its heaviest companion. The heavy trial bounds their combined profit by one. Since $\Gamma_2>1$, some items remain in a maximizing packing. The survivors have $W+d\le R$. Conversely, take a feasible residual packing of positive profit. Apply Lemma~5 to its weights at budget $R-d$. Its new maximum $d'$ can only decrease. Its most expensive weight is $d'$. Add an item of weight $C-R$ priced at $1-v_{d'}$, writing $v_{d'}$ for the price at that weight $d'$. No light trial admits the heavy item, and its own trial earns one. Pack it with an extra copy of $d'$ and the residual packing. This adds exactly one to the residual profit with just one new type. The proof works for each type limit $j\ge2$.

\parthead{Restrict the search}
Pure copies bound the profit of any survivor of weight $w\le d$ by $w/(C-d+1)$. For $T=\{A\}$ the residual gain satisfies
\begin{equation}
\frac{\lfloor(R-A)/A\rfloor}{\lfloor C/A\rfloor}
\ge\frac{(R-2A+1)/A}{C/A}=\frac{R-2A+1}{C},
\end{equation}
since the integer remainder is at most $A-1$. A winning $d$ must therefore satisfy
\begin{equation}
\frac{R-d}{C-d+1}\ge\frac{R-2A+1}{C}.
\end{equation}

After cross multiplication the difference is $C(2A-1-d)+(R-2A+1)(d-1)$. Since $R<C/2$ and $d\ge2$, this is strictly less than $C(4A-3-d)/2$. Consequently $d\le4A-4$. Formula~\eqref{eq:single} also includes feasible, nonwinning weights above this cutoff.\QED

Among residual maximizers use the fewest distinct weights, say $m$, and drop any unused ones. Lemma~5 allows us to use the recursive prices, now strictly increasing by minimality. Indeed an optimal packing still earns its optimal value after repricing, and an equality would allow deletion. Its subset sums are distinct, so $2^m\le 1+m(4A-4)$ and $m=O(\log A)$. Each used weight occurs with positive multiplicity $x_i$. For its actual value $Y$ the pure-copy tests give
\begin{equation}\label{eq:pure}
 Y\le\sum_i\frac{x_i}{\lfloor C/w_i\rfloor}
 \le\frac{R-d}{C-d+1}<\frac12-\frac{d}{2C}.
\end{equation}

\section{Why three weights suffice at fixed accuracy}\label{sec:approx}
Put $Q=C/A$. For $C>4A$ take $w=A$ in~\eqref{eq:single} to get
\begin{equation}\label{eq:coarse}
 0\le\Delta_3\le\Delta_2<\frac12-\frac{R-2A+1}{C}\le\frac{2A}{C}.
\end{equation}

\Thm{Lemma 7}
For $Q\le\sqrt A$ we have $\Delta_3=0$ and $\Delta_2\le1/28$.

\parthead{Proof}
For $C\le4A$ use Section~\ref{sec:residual}. Otherwise apply Lemma~6. Assume $m\ge2$, since one residual type gives a two-type menu. We compare with two chosen prices to restrict the quotients.

Write $u$ for the lightest residual weight, $p=\lfloor C/u\rfloor$, and $N_0$ for the number of residual copies plus one companion of weight $d$. We have $u\ge A\ge Q^2\ge p^2$, $N_0\ge3$, $N_0u<C/2$ and $p\ge6$. The first price is $1/p$. Put $q=p-2$ for odd $p$ and $q=p-3$ for even $p$.

\textbf{A comparison using two light weights.} Choose a new light menu with
\begin{equation}
y=\lfloor C/(q+2)\rfloor+1,\qquad z=\lfloor(C-y)/q\rfloor+1.
\end{equation}

Since $C\ge(q+2)^3$, we have $y\ge u$, $\lfloor C/y\rfloor=q+1$ and
\begin{equation}
z-y>\frac{C-(q+1)y}{q}\ge\frac{(q+2)^2-(q+1)}q>q.
\end{equation}

Also $y-q\le C-qz<y$. Both remainders are below $y$, so we may assign the pure prices $1/(q+1),1/q$ simultaneously. Since $(q-1)z+2y<C$, we can take $(q-1)/2$ copies of $z$ and one $y$, then reserve one $z$ for the companion. At $q=3$ only $y$ remains and a companion of weight $y$ fits as well. Completion gives
\begin{equation}
Y\ge V_q=\frac{q-3}{2q}+\frac1{q+1}
=\frac12-\frac{q+3}{2q(q+1)}.
\end{equation}

\textbf{The count is forced.} First $d<11u/6$. For $p\le8$ use $2d+(N_0-2)u<C/2$. For $p=9,10$ the same argument works if $N_0\ge4$, while $N_0=3$ gives $Y\le1/p+1/4<V_7$ since $d<C/4$. For $p\ge11$, use $q\ge p-3$ and the pure-copy upper bound to obtain
\begin{equation}
d/u<(p+1)(q+3)/(q(q+1))\le (p+1)p/((p-3)(p-2))\le11/6 .
\end{equation}

Each used weight $w$ now has price at most $w/(C-u)$. This follows from its pure price if $r_w=C\bmod w<u$. Otherwise the main-item test admits $u$, worth $1/p\ge u/C$, and $r_w<d<11u/6\le(2-u/C)u$. Hence $(1-u/C)w/(C-r_w)\le w/(C-u)$. Keeping one copy of $u$ at its actual price gives
\begin{equation}
Y<\frac12+\frac1p-\frac{d+u/2}{C-u}.
\end{equation}

Whenever $d>C/j$, this gives $Y<U_j=1/2+1/(2p)-(1+1/p)/j$ because $u/(C-u)>1/p$. For $j=q$, we have $V_q-U_q=((p-q)(q-1)+2)/(2pq(q+1))>0$. Thus all quotients are at least $q$. If $N_0\le(q+1)/2$, then $Y\le1/p+(N_0-2)/q<V_q$. Since $N_0<(p+1)/2$, necessarily $p$ is even and $N_0=p/2$.

\textbf{Rounding the next weight.} Put $\nu=C-pu>0$ and $\beta=\lfloor\nu/(p-1)\rfloor+1$. If $(p-2)\beta<\nu$, then $(p-2)/2$ copies of $u+\beta$ and one $u$ fit below $C/2$. As $u-p+1\le C-(p-1)(u+\beta)<u$, both pure prices coexist. Reserving one largest copy gives
\begin{equation}
Y\ge\frac{p-4}{2(p-1)}+\frac1p.
\end{equation}

This forces $d\le C/(p-1)$ by the preceding upper bound. Indeed the display exceeds $U_{p-1}$ by $1/(2p(p-1))$.

If $(p-2)\beta\ge\nu$, put $\gamma=\nu/(p-2)$. Combining $(p-1)(\beta-1)\le\nu\le(p-2)\beta$ gives $\beta\le p-1$, so $u\ge p^2>p(p-1)\ge p\gamma$. Assign each copy, including the companion, the integer $t=p-\lfloor C/w\rfloor$. Every used $w>u$ has $t\ge1$ by strict price ordering. For $t=1$ the remainder cannot admit $u$, since the price would be at most $(1-1/p)/(p-1)=1/p$. Thus $w-u\ge \beta$. For $t\ge2$, use $u>p\gamma$ to get
\begin{equation}
w-u>\frac{(t-1)u+\nu}{p-t+1}>\frac{tp-2}{p-t+1}\gamma\ge t\gamma.
\end{equation}

The offsets sum to less than $C/2-N_0u=\nu/2$. Thus the sum $\sigma$ of the integers $t$ is less than $\nu/(2\gamma)=p/2-1$, so $\sigma\le p/2-2$. Their maximum $h$ occurs at least twice. If $h\ge2$ then $p\ge12$. Removing the companion and using the gain $1/(p-t)-1/p$ as an upper bound on each price increase gives
\begin{equation}
p(Y-1/2+1/p)\le\frac{\sigma-h}{p-h}
\le\frac{p/2-4}{p-2}\le p(V_{p-3}-1/2+1/p).
\end{equation}

The last difference is $(p-12)/(2(p-3)(p-2))$. In this case the feasible comparison giving $V_{p-3}$ is optimal and uses at most two light types.

In all other cases the quotients are $p$ and possibly $p-1$. A weight above $u$ must have quotient $p-1$ and admit no extra item, so the recursion assigns it price $1/(p-1)$. Strict price ordering allows at most one such weight. Completion gives the claimed three types. In every case $Y\le(p-4)/(2(p-1))+1/p$, since $V_{p-3}$ is smaller. Taking $p/2$ copies of $u$ including the companion gives a two-type comparison with gain $1/2-1/p$. The loss is at most
\begin{equation}
\frac{p-4}{2p(p-1)}\le\frac1{28},
\end{equation}
because $(p-7)(p-8)\ge0$ for integer $p$. \QED

\parthead{Sharpness and endpoints}
Set $C=9A$, with $A\ge81$. Every $k=\lfloor R/w\rfloor$ in~\eqref{eq:single} satisfies $k\le4$ and $\lfloor C/w\rfloor\ge2k$. Thus $\Gamma_2\le1+3/8$. With $q=7$, $y=A+1$ and $z=\lfloor(9A-y)/7\rfloor+1$, the feasible comparison in Lemma~7 gives $\Gamma_3\ge1+2/7+1/8$. These values differ by $1/28$. For $Q>\sqrt A$ the bound~\eqref{eq:coarse} is below $2/\sqrt A$. Consequently $\sup_C\Delta_2=1/28$ as soon as $A\ge 56^2$, and $\sup_C\Delta_3\le2/\sqrt A$. As $\Gamma_1=1$ and $\sup_C\Gamma=3/2$, this proves Theorem~1 for positive errors. At $A=37$, equality takes five types at $C=720$ but four at $1181$ (Appendix~\ref{app:adaptive}).

\section{Why equality can require many weights}\label{sec:exact}

\Thm{Theorem 8}
With $a=\log_2 A$ we have
\[
 a-3\log_2 a-O(1)\le s(A)\le a+O(1).
\]
For each sufficiently large $A$ infinitely many capacities realize the lower bound.

\parthead{Upper bound}
By Lemma~7 we may assume $Q>\sqrt A$. For all sufficiently large $A$ some weight $e$ occurs at least $4m$ times. Otherwise $W<16Am^2$ and $Y\le W/(C-d+1)=o(1)$ uniformly in this range. Yet the singleton $A$ gives $Y\ge(R-2A+1)/C=1/2-o(1)$ as a lower estimate.

All subset sums of the other $m-1$ weights are distinct modulo $e$. Otherwise cancel common terms in two colliding subsets. Their weight difference is $je$ for some integer $j$ with $|j|e\le(m-1)d<4me$. Add $|j|$ copies of $e$ to the lighter side. The two disjoint bundles now have the same weight and either can be removed from the original packing, so optimality forces equal profit. Repeatedly replace the originally heavier side by the augmented lighter side. In a tie choose either nonempty side to remove. No removed type is replenished, so one disappears. No new type is introduced, $W$ is unchanged and $d$ cannot increase. This contradicts minimality. Thus $2^{m-1}\le e<4A$, giving $s(C,A)<a+4$.
\subsection{An elementary selection argument}\label{sec:select}

The lower bound needs a prime $e$ and smaller primes $w_i$ such that the differences $e-w_i$ have distinct exponents of two. We extract them from a dense interval. Write $\nu_2(h)$ for the largest $t$ such that $2^t$ divides $h\ne0$.

\Thm{Lemma 9}
Let $n\ge4$ distinct integers lie in an interval of $J$ consecutive integers. Some member $e$ has at least $\max\{0,\lfloor\log_2(n^2/(16J))\rfloor\}$ smaller members $w_i$ with pairwise distinct $\nu_2(e-w_i)$.

\parthead{Proof}
Choose a power of two $M$ with $n/4<M\le n/2$. Partition the interval into consecutive blocks of $M$ integers, shortening the last if necessary. Mark each integer in the set whose residue modulo $M$ has occurred in an earlier block. There are at least $n-M\ge n/2$ marked integers, since within one block residues are distinct. There are at most $2J/M$ blocks. Some block therefore has $r\ge nM/(4J)>n^2/(16J)$ marked integers.

Read their distinct residues as binary strings of length $\log_2 M$, least significant bit first. In the resulting binary tree, some leaf has at least $\log_2 r$ branching ancestors, by contracting vertices with one child. Let $e$ correspond to that leaf. At each branching ancestor choose a leaf in the other child, and take an \emph{earlier} representative $w_i$ of its residue. This is possible because that leaf is marked. The first differing bit is exactly $\nu_2(e-w_i)$, and $w_i<e$ regardless of the order within the chosen block.\QED

By the prime number theorem there are $\gg A/a$ primes in $[A,3A/2]$. Partition this interval into blocks of $J=\lfloor A/(200a)\rfloor$ integers with a possible final short block. One block contains $n\gg A/a^2$ primes. Lemma~9 supplies an $e$ and $k=a-3\log_2 a-O(1)$ earlier primes, taking a subset if necessary. Thus $2^k=o(A)$ and the differences $h_i=e-w_i$ have sum $D\le k(J-1)\le A/100$. All estimates below concern sufficiently large $A$.

\subsection{How to exclude every simpler menu}
We will prescribe the capacity remainders so that the most profitable packing under pure-copy caps is unique. First we force the maximum weight to be $e$ and rule out all unselected weights. Next the budget fixes the sum of the offsets $h_i$. The distinct exponents from Lemma~9 then force one copy of every $w_i$. Finally we verify that the winning prices are jointly feasible for $H$.

For the selected $e$ and an even capacity $C$, write $r_w=C\bmod w$, $r=r_e$ and $U=2e-r$. A residual packing of total weight $W$ and maximum weight $d$ has profit at most the sum $Y'$ of its pure prices, counting every copy. Put
\begin{equation}
Y'=\sum_w\frac{w}{C-r_w},\qquad
Y_0=\frac{R-e}{C-r},\qquad E=C(C-r)(Y_0-Y').
\end{equation}

Small $E$ favors a packing. For $d\ne e$, suppose that $2d-r_w\ge U+1$ for every used weight. At a weight $j$ of largest remainder we obtain
\begin{equation}
Y'\le\frac{R-d}{C-r_j}
=\frac12-\frac{2d+2-r_j}{2(C-r_j)}\le\frac12-\frac{U+3}{2C}.
\end{equation}

Indeed $R=C/2-1$. Subtracting from $Y_0=1/2-(U+2)/(2(C-r))$ gives
\begin{equation}
E\ge\frac{C-(U+3)r}{2}.
\end{equation}

For $d=e$, subtraction instead gives
\begin{equation}
E=C(R-e-W)+\sum_w\frac{Cw(r-r_w)}{C-r_w}.
\end{equation}

Order the offsets just chosen by strictly increasing $\nu_2(h_i)$. Set
\begin{equation}
D=\sum_i h_i,\quad r=e-2D+2,\quad U=2e-r,\quad
b_i=2^{k-i},\quad t_i=\lceil e(2h_i+b_i)/w_i\rceil,\quad P_i=w_i t_i .
\end{equation}

We record the inequalities needed below. Since $k\ge2$ and the offsets are positive even integers, $2D-2>\max_i h_i$ and hence $r<\min_i w_i$. Also $r\ge0.98A$, $U\le1.52A<2A$ and $2^k=O(A/a)=o(A)$. Rounding up gives $2h_i+b_i\le P_i/e<2h_i+b_i+1$. Consequently, for all sufficiently large $A$,
\begin{equation}
\sum_i P_i+e<e(2D+2^k+k+1)<Ar<e^2.
\end{equation}

In particular $0<t_i<r$ and $t_i>2h_i$.

Choose an even $C>4e^3$ with remainders $r_j=C\bmod j$ for $A\le j\le U$ prescribed by
\begin{equation}
r_e=r,\qquad r_{w_i}=r-t_i,\qquad r_j=0\quad\text{at all other weights in this interval}.
\end{equation}

No selected prime has another multiple in this interval. Combine the unselected moduli and two by their least common multiple, then apply the Chinese remainder theorem with the distinct odd selected primes. This yields an infinite progression. The first solution above the threshold has $\log C=O(A)$ since the logarithm of the least common multiple through $2A$ is $O(A)$ by the prime number theorem.

\textbf{A comparison for every menu.} In every residual packing with $d\ne e$, each used $j$ satisfies $2d-r_j\ge U+1$. For $j=w_i$ use $t_i>2h_i$. For $j=e$ use $d>e$. At other weights use $2A>U$ or $j>U$. Hence $E\ge(C-(U+3)r)/2>e^2$. When $d=e$ use the exact difference formula above.

\textbf{Forcing the total offset.} Since $e$ is odd and $2R=C-2\equiv-2D\pmod e$, one has $R\equiv-D\pmod e$. Take one copy of each $w_i$ and fill $R-e$ exactly with additional copies of $e$. There is room for at least one such copy by $C>4e^3$ and $k=O(\log A)$. Let $Y_*$ be the bound $Y'$ for this packing. The copies of $e$ cost zero. Each $w_i$ costs an amount in $[P_i,P_i+1)$ because $P_i<e^2$, $r_{w_i}<e$ and $P_i r_{w_i}<C-r_{w_i}$. Thus the proposed cost is less than $\sum_i P_i+e<Ar$.

Any packing matching or beating this bound must have $d=e$. One unit of slack costs $C$ and an unselected weight costs at least $Ar$. Hence only selected weights occur and $W=R-e$. Their multiplicities $x_i$ at $w_i$ satisfy $\sum_i x_i h_i\equiv D\pmod e$. The sum is nonnegative and $0<D<e$. A sum of at least $D+e$ costs more than $2e^2$ by $P_i\ge2eh_i$. Therefore $\sum_i x_i h_i=D$.

\textbf{Forcing the multiplicities.} At the first $i$ with $x_i\ne1$, reduction modulo $2^{1+\nu_2(h_i)}$ cancels all later terms. Thus $x_i$ is odd and at least three. Subtract $2eD$ from the integer costs and divide by $e$. Each adjusted unit cost lies in $[b_i,b_i+1)$. Even if all later items are omitted, the increase is at least
\begin{equation}
2b_i-\sum_{j>i}(b_j+1)=2^{k-i}+1-(k-i)\ge2.
\end{equation}

In the original units this costs at least $2e$ more, exceeding the total rounding error of less than $e$ in the proposed packing. Hence the maximum pure-copy bound forces $x_i=1$ for all $i$.

\textbf{Transferring the bound to every extremizer.} The light prices $v_w=w/(C-r_w)$ are simultaneously feasible because each selected remainder is at most $r<\min_i w_i$. Moreover
\begin{equation}
v_{w_i}=\frac{w_i}{C-r+t_i}<\frac{e}{C-r}=v_e .
\end{equation}

Add $(C-R,1-v_e)$ and reserve a companion of weight $e$. This menu attains $1+Y_*$. For any maximizing packing containing a heavy item, its normalized profit $Z$ therefore satisfies
\begin{equation}
1+Y_*\le Z\le 1+Y'\le1+Y_* .
\end{equation}

All inequalities are equalities. We have $d=e$, $W=R-e$ and exactly one copy of each $w_i$ among the survivors. The two deleted items weigh at least $C-R$ and $e$, respectively. The capacity forces both lower bounds to be tight. A tie without a heavy item would give a two-type maximizer with one by Lemma~6, an impossibility. Lemma~5 gives attainment under each size limit, so $\Gamma_{k+1}<1+Y_*$ and $s(C,A)=k+2$ throughout the progression.\QED

\parthead{Why the limits differ}
Fix $A$. By Lemma~6 the integer $s(A)=k$ is finite, so some capacity realizes it. If $k>1$ then $\Delta_{k-1}>0$ there, forcing $s_\varepsilon(A)=k$ below that gap. For $k=1$ this is automatic. Hence taking $\varepsilon\downarrow0$ first gives divergence as $A\to\infty$. At fixed $\varepsilon\in(0,1/28)$ Section~\ref{sec:approx} gives eventual equality to three, proving Theorem~1.\QED

\section{Bin packing and restart schedules}\label{sec:restart}

\parthead{Online bin packing}
Epstein and Levin~\cite{Epstein2008} tailor an algorithm to two known sizes. Epstein~\cite{Epstein2024} bounds item size. We fix the rule and vary the number of sizes. Etz~\cite[Theorem 1.1]{Etz2026} studies a related question for the modified integer round-up property, proving that any counterexample needs at least twelve sizes. On $\{w/C:w=A,\ldots,C\}$, Harmonic$_m$~\cite[Section 2]{Lee1985} with $m>C/A$ has asymptotic competitive ratio $\Gamma_j^T$ for inputs of at most $j$ sizes. Size $w/C$ lies in class $q=q(w)$, the interval $(1/(q+1),1/q]$. Any $q$ class members fit together and $q+1$ do not. Hence $N_q$ members use $\lceil N_q/q\rceil$ bins. Charging $p(w)=1/q$ per item~\cite[Section 1.2]{Sharma2020} counts bins with error below $j$. Each optimal bin carries at most $\Gamma_j^T$. Conversely, $n$ copies of a maximum-charge pattern pack in $n$ bins and the charge bound rules out fewer. Take the large-input limit before varying the grid and $m$.

In particular the transitions in Theorems~4 and 4a hold across these grids. At $A=6$, $C=41$, Section~\ref{sec:classical} gives $\Gamma_2^T=3/2$, $\Gamma_3^T=5/3$. Six copies of $(21,14)$ or $(21,14,6)$ need six optimal bins since $21>41/2$. Harmonic$_7$ uses nine and ten bins respectively. Repetition preserves both ratios.

\parthead{Restarts}
A common cutoff allows a shorter final run after restart costs. Mixed schedules can win~\cite{Lorenz2016,Lorenz2021}. We use the logarithmic formulation~\cite[Section 6.1]{Silverthorn2012} to refine Corollary~13 of~\cite{Preprint} by counting completion times.

\Thm{Corollary 10}
Let run times be independent and identically distributed positive integers. The first start is free and each restart costs $\tau\ge0$ integer steps. For integers $B,j\ge1$ put $A=\tau+1$, $C=B+\tau$. Among laws with at most $j$ atoms in $\{1,\ldots,B\}$, the largest success probability gap between an optimal predetermined schedule and the best common cutoff by deadline $B$ is
\[
 F(\Gamma_j(C,A)),\qquad F(x)=(1-1/x)x^{-1/(x-1)}\quad(x>1),\qquad F(1)=0.
\]
If the unrestricted maximum is positive, $s(C,A)$ counts the fewest completion times needed by $B$ to attain it. For fixed $\tau$, the unrestricted supremum over deadlines and distributions is $4/27$, never attained.

\parthead{Proof}
Let $p(d)$ be the probability of success by step $d$. If $p(B)=0$ success by $B$ is impossible. If $p(B)=1$ one run suffices. Either way the gap is zero. Otherwise write $g(d)=-\ln(1-p(d))$. A schedule of lengths $d_i$ fails with probability $\exp(-\sum_i g(d_i))$. Charging each run the weight $d_i+\tau$ and adding $\tau$ to the deadline accounts for the free start. A remainder $r$ earns $g(\max(0,r-\tau))$. Thus the best log profits are $Z$ and $H$.

Extend any menu to a staircase by giving each weight the best profit at or below it, or zero. Substitution preserves $Z$. For $H$, replace a new positive main item by a no-heavier original of equal profit. With unchanged copy count, the remainder only grows. Otherwise an extra copy covers the old bonus by monotonicity, since the old remainder was smaller than the old weight. A zero-profit main item earns no bonus for the same reason. Conversely the positive jumps recover this staircase, one per possible completion time up to $B$.

For $Z/H=x>1$, scale profits to any $H=h>0$, taking $p(d)=1-e^{-g(d)}$ and placing residual mass after $B$. The loss $e^{-h}-e^{-xh}$ peaks at $h=\ln(x)/(x-1)$ with value $F(x)$ and increases strictly in $x$ for fixed $h$. Lemma~5 gives attainment for each type limit, proving the witness claim. If $Z=H$ the loss is zero.

Section~\ref{sec:fixed} gives $Z/H\le Z/L_1<3/2$ even for $A<4$. The last construction of Proposition~3 tends to $3/2$ for every fixed $A$. Hence the unattained supremum is $F(3/2)=4/27$.\QED

\parthead{Example}
For $\tau=80$, $B=649$, we have $C=9A=729$. Section~\ref{sec:approx} gives $\Gamma_2=11/8$, $\Gamma_3=\Gamma=79/56$. A third completion time raises the maximum loss from $11.666\%$ to $12.596\%$ (Appendix~\ref{app:restart}).

\parthead{Three rules at the same capacity}
Table~\ref{tab:common} compares the rules at $A=40\,000$ and $\varepsilon=0.01$.
\begin{papertable}
\caption{Minimum test sizes at selected capacities and over ranges of capacities.}\label{tab:common}
\begin{tabular}{@{}lrrr@{}}
\toprule
Capacity & $L_1$ & $L_{20\,000}$ & $H$\\
\midrule
$120\,000$ & 3 & $20\,002$ & 1\\
$360\,000$ & 3 & $20\,002$ & 3\\
All sufficiently large & 2 & 2 & 2\\
All capacities & 3 & $20\,002$ & 3\\
\bottomrule
\end{tabular}
\end{papertable}
At $3A$ use Propositions 2--3 and $H=Z$. At $9A$ the sharpness argument after Lemma~7 gives $\Gamma^H=1+23/56$ and $\Delta_2^H=1/28$. For either list restrict the menu to $b+1$ types. If it contains a heavy type, $L_b=H$. Otherwise normalize $L_b=1$. For $b=A/2$, the light-only bounds of Proposition~2 give at most $1+\max\{1/3,3/7\}$, using $D=3A$. For $b=1$ each of the $\ell\le2$ items above $C/3$ earns at most $1/2$, and smaller items have density below $4/(3C)$ by repetition. The total is at most $\ell/2+4(1-\ell/3)/3\le13/9$. Thus the gaps are at least $4/9-3/7=1/63$ for the long list and $1/2-1/360\,000-4/9$ for the short one. Both exceed $0.01$.

\parthead{What large capacities miss}
Fix $A\ge4$ and $1\le b\le\lfloor A/2\rfloor$. For $P\in\{L_b,H\}$, $\Gamma_2^P\to3/2$ (Proposition~3) and $\Gamma_1^P=1$. Thus each fixed $0<\varepsilon<1/2$ eventually requires two weights. Covering all capacities multiplies this count by exactly $(b+2)/2$ for $L_b$ when $\varepsilon<\theta_b$ ($10\,001$ here), and by $3/2$ for $H$ at fixed $\varepsilon<1/28$ and sufficiently large $A$. For $T$ fix $A$ and let $\varepsilon\downarrow0$. Theorem~4a gives a lower limit of at least two for the multiplier. A natural next question is how often uniformly sampled capacities reveal a substantial fraction of the worst-case gap, even when the sampling interval $[N,2N)$ can be chosen in advance.

\begingroup
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {12pt plus 3pt minus 2pt}{5pt plus 2pt minus 1pt}{\normalsize\bfseries\boldmath}}
\makeatother
\section*{Data and code availability}
The companion archive~\cite{YinSoftware} (version~1.0.0) contains the Lean~4 proofs, selected audit records, and the Python programs and reference outputs for eight finite checks. Appendix~\ref{app:formal} gives instructions for reproducing the checks. The proof of Theorem~4a requires no enumeration.

\section*{Declaration of generative AI and AI-assisted technologies in the manuscript preparation process}
The author used OpenAI Codex to assist with drafting, translation and typesetting. Appendix~\ref{app:formal} describes its use in the research. The author reviewed the AI-assisted material, checked the proofs and references, edited the manuscript as needed, and takes full responsibility for its content.

\section*{Funding}
This research did not receive any specific grant from funding agencies in the public, commercial, or not-for-profit sectors.

\section*{Declaration of competing interest}
The author declares no known competing financial interests or personal relationships that could have appeared to influence the work reported in this paper.

\section*{Acknowledgements}
The author developed Pangpang Research and used it to manage literature searches and verification records.

\par\endgroup

\small\setlength{\bibsep}{.55pt plus .3pt minus .25pt}

\clearpage
\setcounter{section}{0}
\renewcommand{\thesection}{\Alph{section}}
\numberwithin{table}{section}
\numberwithin{equation}{section}
\renewcommand{\theHtable}{appendix.\arabic{section}.\arabic{table}}
\renewcommand{\theHequation}{appendix.\arabic{section}.\arabic{equation}}
\renewcommand{\theHsection}{appendix.\arabic{section}}
\begin{center}
{\Large\bfseries Appendices. Proofs and exact checks\par}
\end{center}
\section{When is the classical bound sharp?}\label{app:grid}

Use the cap prices from Section~3. An item of quotient $q$ costs $1/(q+1)<w/C$, so total cost is below one. List copies in nondecreasing order of $q$. After the prefix $d_1,\ldots,d_{i-1}$, the remaining cost is below $1/d_i$ by telescoping. Thus the next $q$ is at least $d_i$. If larger at $i<j$, the suffix earns less than $(1+1/(d_i+1))/d_i=1/d_i+1/d_{i+1}$ by its profit per unit cost. To reach $S_j$, the first $j-1$ copies must therefore have quotients $d_1,\ldots,d_{j-1}$. Each occurs only once since $2/(d_i+1)\ge1/d_i$. With at most $j$ types, at most one remains. For $x\ge1$ copies the cost $x/(q+1)<1/d_j$ gives $q\ge xd_j$, proving the bound. Equality requires $q=xd_j$. The last copies together weigh at least $A$ and strictly more than $xC/(xd_j+1)\ge C/(d_j+1)$. Integer weights now give the stated necessity.

Conversely, choose the indicated $j$ weights. The lower endpoints $C/(d_i+1)$ sum to $C(1-1/D)$, where $D=d_{j+1}$. If the weights fit, each exceeds its endpoint by at most $C/D\le C/d_{i+1}$, so the quotients are precisely $d_i$ and the weights distinct. One of each earns $S_j$. Attainment can fail. At $A=2,C=5,j=2$, equality requires weights 3 and 2 priced at 1 and $1/2$. Recursive total-value greedy breaking ties toward the heavier item then takes both.

For $j\ge2$ and $A\le d_j$ the sum is at least $(C+1)(1-1/D)$, with equality at $C=D-1$ since every $d_i+1$ divides $D$ and the smallest weight is $d_j$. Smaller capacities fail. At $C=(j-1)D$ the sum is $C+1$. Above this capacity the sum is at most $C(1-1/D)+j<C+1$. For $j=4$ the thresholds are 1805 and 5418.

For fixed $A,j$, $A$ eventually stops binding and $\Gamma_j^T=S_j$. Hence $\Gamma^T\to S_\infty$ from below, and $\Delta_j^T\to E_j$. No finite gap equals $E_j$, since cap prices are rational but $S_\infty$ is irrational. A denominator $h$ for $S_\infty$ would give $1/(hd_j)\le E_j\le2/D$ for all $j$, since $d_i\mid d_j$ for $i\le j$. For fixed $\varepsilon>0$, $s_\varepsilon^T(C,A)$ eventually equals $\min\{j:E_j\le\varepsilon\}$ even at equality. This is $\log_2\ln(1/\varepsilon)+O(1)$ as $\varepsilon\downarrow0$, since $1/D\le E_j\le2/D$ and $\ln D=\Theta(2^j)$.

\parthead{Four types, uniformly}
In Theorem~4 only $m\ge5$ remains. The first two items have quotients 1 and 2, each occurring once. As $R<C/6$ accommodates three distinct remaining types, $\Delta_4^T$ is at most the loss from keeping two types on $R$ at the original prices $p(w)$.

For $31\le C<1806$, exact computation gives a maximum of $1/1848$ at $(C,A)=(168,2)$, with residual values $103/616$ and $1/6$. To reproduce it for all $269\,061$ pairs $1\le A\le R$, initialize $V(r)=P(r)=0$ for $0\le r\le R$ and $B=0$. For $w=R,\ldots,1$ update
\[
 B\gets\max_{0\le n\le R/w}\{B,np(w)+P(R-nw)\}.
\]
For $r=w,\ldots,R$ set $V(r)\gets\max(V(r),p(w)+V(r-w))$ and $P(r)\gets\max(P(r),\lfloor r/w\rfloor p(w))$. At $A=w$, $V(R)$ is unrestricted, $P$ uses at most one type and $B$ at most two, by separating copies of the new type. Record $V(R)-B$. Use integers as in \texttt{check\_tail.py}.

Now $C\ge1806$. Suppose the third quotient is six. If the fourth is $42$, then $\Gamma_4^T=S_4$. If it is larger, all quotients from the fourth on are at least $43$. Merging these items loses less than $1/(42\cdot43)$ since they weigh less than $C/42$ in total and the merged item earns at least its normalized weight.

For third quotient at least seven put $z=R/C\in[299/1806,1/6]$ and $h=\lfloor C/(R-A)\rfloor\in\{6,7,8,9\}$ since $3A\le R$. Take $u=\lfloor C/(h+1)\rfloor+1$ and $R-u$. Both are at least $A$, since $C/10<u\le R-A$. They earn at least $z+1/(h(h+1))-1/C$. If $h=6$ the residual optimum is at most $z+z/7$. Otherwise each normalized weight $x$ is at least $y=z-1/h>0$ and earns at most $x+f(x)$, where $f(x)=x^2/(1-x)$. This increasing convex function vanishes at zero, so merging into three groups, raising the sum to $z$ and concentrating all excess in one group gives
\[
 \sum f(x)\le f(2/h-z)+2f(y)<1/(h(h+1)).
\]
Check both endpoints by convexity for $h=7,8,9$. Thus the loss is at most $1/C\le1/1806<E_4$.

\newpage
\section{Why five or more types behave differently}\label{app:five}

Put $k=j-2\ge3$, $t=d_k$, $D=d_{k+1}=t(t+1)$ and $A=1$. We choose $C=(N+1)D-1$ to leave exactly $N$ units after a forced prefix. Cap prices are nearly proportional to weight on this small remainder. The rounding errors will favor three distinct types over any two. Table~\ref{tab:tail} gives the choices in each case.

\begin{papertable}
\caption{Tail parameters and bounds on the remainders in the order of the listed weights.}\label{tab:tail}
\begin{tabular}{@{}lrrrrll@{}}
\toprule
Case & $N$ & $w$ & $B$ & $L$ & Weights $x$ & Upper bounds on $C\bmod x$\\
\midrule
$k=3$ & 33 & 28 & 768 & 732 & $28,\ldots,33$ & $27,6,17,1,19,8$\\
$k\not\equiv3\bmod4$ & 18 & 14 & 188 & 176 & $14,\ldots,18$ & $13,8,9,7,5$\\
Other & 38 & 34 & 1060 & 1022 & $33,\ldots,38$ & $20,31,27,17,9,3$\\
\bottomrule
\end{tabular}
\end{papertable}

Use one item of weight $(C+1)/(d_i+1)$ for each $i\le k$. These integers have quotients $d_i$ and sum to $C-N$. Finish with $w,N-w-1,1$. Write $r_x=C\bmod x$. A tail of total weight $W\le N$ earns
\[
 W/C+U/C^2,\qquad U=\sum_x xr_x C/(C-r_x)
\]
with copies counted separately. For the chosen tail $U\ge\sum_x xr_x=B$. Without $w$, $L$ bounds $\sum_x xr_x$.

\parthead{The first $k$ items are forced}
Any packing within $1/C^2$ of this one beats $S_k$, forcing the first $k-1$ quotients by Appendix~\ref{app:grid}. If the next exceeds $t$, the remaining profit is at most
\[
 (1+1/(t+1))\big((C+1)/t-1\big)/C
 =1/t+N/C+1/(DC).
\]
This falls short by more than $1/C^2$ since $B-C/D>B-N-1>1$. Therefore all $k$ quotients occur. Replacing their weights by the indicated minima leaves budget $N$. The smallest prefix weight $(N+1)t$ exceeds $N$, so none can recur. With $j$ types only two types remain.

\parthead{The last two types cannot suffice}
Slack gives profit below $N/C$ on the tail, since $U\le N(N-1)C/(C-N)<C$ by $C>N^2$. Without $w$, the table gives $\sum xr_x\le L$. Indeed, if every part is below the tabulated range, maximize $\sum x(x-1)$ by convexity at $27+6$, $13+5$ or $32+6$, respectively. Otherwise there is only one large part $x$, and the rest contributes at most $(N-x)(N-x-1)$. Thus $U\le LC/(C-N)<B-1$, using $C=1427$ in the first row and $C\ge34313$ otherwise.

With $w$ present, the remaining 5 or 4 units must be filled by copies of a divisor of 5 or 4. Their contribution to $U$ is at most $10C/(C-5)$ or $4C/(C-4)$, respectively, while the proposed completion contributes at least 12 or 6. Again the gap exceeds one in these units.

\parthead{Checking residues}
The entries at $w$ are exact. For $x=1,\ldots,5$ the first row gives $0,1,2,3,2$. For $x=1,\ldots,4$ the other rows give $0,1,2,1$. To check all rows, start $D_0=1$, $D_{i+1}=D_i(D_i+1)$, so $D=D_k$. For each modulus in the last two rows including 1 through 4, iteration gives $D_{17}\equiv D_5$. Take column maxima over all applicable $k=3,\ldots,16$, covering each position of the period. \texttt{check\_tail.py} records every row and at $C=1427$ gives $\Gamma_5^T=4817/2850$ and $\Gamma_6^T=\Gamma^T=64397243/38100900$ by unrestricted and type-limited tables.

Hence $\Delta_j^T>1/C^2>1/(39D)^2$. Since $d_{j+1}\ge D^4$, $E_j\le (1+2/d_{j+1})/d_{j+1}<1.01/D^4$. Thus $\Delta_j^T/E_j>D^2/(1.01\cdot39^2)>1$ for $D\ge42$, and the factor diverges.

\section{Density shortlist examples}\label{app:lists}
Entries in Table~\ref{tab:lists} are (weight, profit). $L_b$ breaks density ties in favor of larger weights.
\begin{papertable}
\caption{Density shortlists with a heavy type.}\label{tab:lists}
\begin{tabular}{@{}rrrllrrc@{}}
\toprule
$A$ & $C$ & $b$ & Light types $(w,w)$ & Heavy type & $L_b$ & $Z=H$ & $Z/L_b$\\
\midrule
4 & 12 & 2 & $4\le w\le6$ & $(8,12)$ & 12 & 16 & $4/3$\\
4 & 14 & 2 & $5\le w\le7$ & $(9,14)$ & 14 & 19 & $19/14$\\
4 & 15 & 2 & $5\le w\le7$ & $(10,15)$ & 15 & 20 & $4/3$\\
$40\,000$ & $120\,000$ & $20\,000$ & $40\,000\le w\le60\,000$ & $(80\,000,120\,000)$ & $120\,000$ & $160\,000$ & $4/3$\\
\bottomrule
\end{tabular}
\end{papertable}

The optimum pairs the heavy and lightest items. Deleting any other type admits the lightest item to the list. At $C=15$, three copies of weight 5 fit, explaining the exception in Proposition~2. At $C=3A$, $H$ is exact. For $A\ge81$, $C=9A$ forces three types for $H$ at zero error (Section~\ref{sec:approx}).

\newpage
\section{Adaptive choice at two capacities}\label{app:adaptive}

Both examples in Table~\ref{tab:adaptive} appear in~\cite[Sections~5.4, 7.5 and Appendix~D]{Preprint}. At $A=37$ let $\Gamma_j$ be the largest ratio $Z/H$ obtainable using at most $j$ distinct weights. The last column allows any number. The code \texttt{check\_examples.py} computes upper and lower bounds separately for all ten entries.

\begin{papertable}
\caption{Worst optimal-to-adaptive profit ratios for $A=37$ by type limit.}\label{tab:adaptive}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$C$ & $j=2$ & $j=3$ & $j=4$ & $j=5$ & unrestricted\\
\midrule
720 & $13/9$ & $35/24$ & $35/24$ & $33923/23256$ & $33923/23256$\\
1181 & $22/15$ & $183/124$ & $5315/3596$ & $5315/3596$ & $5315/3596$\\
\bottomrule
\end{tabular}
\end{papertable}

At $C=720$ use weights $(37,38,41,43,361)$, prices $(1/19,1/18,1/17,1/16,15/16)$ and counts $(1,4,1,3,1)$. The menu $(38,43,361)$ with corresponding prices and counts $(6,3,1)$ attains $35/24$. The gap $1/2907$ measures the change in the worst ratio when the designer can use a fifth weight. The algorithm is identical in both columns.

\parthead{Upper certificate}
For each type limit and for the unrestricted case, Lemmas 5 and 6 allow us to choose a maximizing residual packing with recursive prices on its used support. Let $u$ be its least weight. Then $v_u=1/h$, $h=\lfloor C/u\rfloor$. Keeping only the constraints involving $u$ bounds the price of each used $w>u$ by
\[
 \frac{1-\mathbf{1}_{C\bmod w\ge u}/h}{\lfloor C/w\rfloor}.
\]
The indicator retains the coupling with the lightest type. For example, at $C=1181$, $u=37$ and $w=44$, the constraint is $26v_{44}+v_{37}\le1$, so $v_{44}\le15/403$ when $v_{37}=1/31$; using $1/26$ instead would violate the normalized trial bound.
Start a knapsack table with one or more copies of $u$. Add larger weights in increasing order. The first copy of a new weight uses one more type, and further copies use none. At weight $w$ read budget $R-w$ with $R=\lfloor(C-1)/2\rfloor$. Enumerating all $u$ covers a maximizer in each column when its largest weight is reached. Add one to restore the deleted pair. The resulting upper bounds coincide with the profits of directly evaluated menus with $H=1$.

\section{Completion times at a fixed deadline}\label{app:restart}

Use deadline $B=649$ and restart cost $\tau=80$. Subtract $\tau$ from each weight to obtain a completion time. The integer log profits in Table~\ref{tab:restart} give the two sharp ratios of Corollary~10 at $C=B+\tau=729$.

\begin{papertable}
\caption{Completion times and log profits at deadline $649$ with restart cost $80$.}\label{tab:restart}
\begin{tabular}{@{}llllrr@{}}
\toprule
Weights & Completion times & Log profits & Optimal counts & $H$ & $Z$\\
\midrule
$82,365$ & $2,285$ & $7,49$ & $4,1$ & 56 & 77\\
$82,93,365$ & $2,13,285$ & $7,8,48$ & $1,3,1$ & 56 & 79\\
\bottomrule
\end{tabular}
\end{papertable}

For a row with $x=Z/56$, write $v(d)$ for the last listed profit at or before time $d$, initially zero. To realize the largest probability gap, set
\[
 \Pr(T\le d)=1-\exp\!\left(-\frac{\ln x}{56(x-1)}\,v(d)\right)\quad(0\le d\le649)
\]
and place the remaining mass at 650. In \texttt{check\_restarts.py}, integer comparisons enclose $F(11/8)$ in $[0.11665,0.11666)$ and $F(79/56)$ in $[0.12596,0.12597)$. The increase lies between $0.930$ and $0.932$ percentage points. The script also compares $122\,060$ menus with their completion curves at capacities through seven.

\section{Additional checks}\label{app:more}

\texttt{check\_pure.py} checks $37\,264$ triples $(A,C,j)$ with $1\le A\le C\le136$ and $j\le4$ by dynamic programming and tests the neighbors of 1805 and 5418. Independently, \texttt{capacity\_audit.py} checks all $1\,629\,915$ pairs $1\le A\le C<1806$ without assuming a forced prefix. For Proposition~2, \texttt{check\_lists.py} compares bounds with constructions for $10\,265$ triples, including $21$ exceptional cases. Its \texttt{common\_capacity} routine checks the three rules at $C=360\,000$. For $b=1$, \texttt{check\_backup.py} also enumerates price breakpoints for 715 pairs.

For $4\le A\le9$, $A\le C\le\max(22,4A)$ and $1\le b\le\lfloor A/2\rfloor$, \texttt{list\_lp.py} enumerates packings and lists. Fixed lists give linear constraints on profits. Weak density inequalities give the same supremum as the stated tie rule. Add an arbitrarily small density increment to the selected types, preserving weights and menu size; they then rank strictly above unselected eligible types, while ties within either group may remain. The perturbed profits converge to the original ones. Exact primal and dual values in $215\,509$ programs confirm $409$ ratios and strict gaps in all $208$ cases with a loss. In the first three shortlist examples of Appendix~\ref{app:lists}, three weights give worst ratios $1,4/3,7/6$.

\section{Formal verification and audit scope}\label{app:formal}

\parthead{Research methods}
The author used OpenAI Codex (CLI version 0.180.0) to search the literature, explore conjectures, develop proofs, write verification programs and run computations. The Python programs check finite calculations against reference results. The formal checks concern statements encoded in Lean. Neither procedure establishes novelty or verifies the references.

\parthead{Formal scope}
The companion development uses Lean 4.37.1. The pinned Mathlib revision is
\begin{quote}\ttfamily
58f6e1abecd1dd1ec62c854c5c1d0aa266502bcf
\end{quote}
The archive's \texttt{README.md} maps the main results to named Lean statements. Table~\ref{tab:audit} distinguishes modules, theorem names and verification targets.

\begin{papertable}
\caption{Formal audit of the frozen proof development on Windows.}\label{tab:audit}
\begin{tabular}{@{}lr@{}}
\toprule
Audit measure & Count\\
\midrule
Local Lean modules in a clean rebuild & 199\\
Theorem records in the axiom audit & 7,916\\
Distinct theorem names & 7,884\\
Repeated records beyond the first occurrence & 32\\
Names involved in those repeated records & 27\\
Named verification targets & 244\\
Declarations checked by Nanoda, including dependencies & 83,430\\
\bottomrule
\end{tabular}
\end{papertable}
The theorem counts include helper results and generated equations, so they do not measure manuscript coverage. The target list and its expression snapshots specify what was checked.

\parthead{Kernel checks}
We rebuilt all 199 local modules from the archived sources on Windows, using cached Mathlib dependencies. The theorem signatures for all 244 targets and the table of axiom dependencies matched the audit records. The only axioms used were \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. A fresh \texttt{leanchecker} replay succeeded. Nanoda independently checked the exported theorems and their dependencies. These checks establish derivability in Lean. Assessing how the formal statements correspond to the claims in the paper requires reading the statements and their hypotheses.

\parthead{Reproduction}
Run the following commands from the root of the extracted archive. The first requires only Python 3.10 or later. Before running the second, follow \texttt{lean/README.md} to set up the pinned dependencies and the two checkers.
\begin{verbatim}
python -I -B -X utf8 numerics/check_all.py
python -I -B -X utf8 lean/replay.py --nanoda --leanchecker
\end{verbatim}
The original audit concerned an earlier version of the manuscript. Later revisions clarified the transfer hypothesis, the proof of Theorem~4a and the scope of recursive pricing in Appendix~\ref{app:adaptive}. The Lean proof sources and numerical programs are unchanged.

\end{document}